\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\hypersetup{
 hidelinks,
 pdftitle={Sharp residual bounds for anchored iterations in CAT(0) spaces, with and without fixed points},
 pdfauthor={Bogdan Dumitru},
 pdfsubject={Sharp bounds for a family of anchored iterations, adaptive anchoring and minimal displacement}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\ql}[4]{\bigl\langle\overrightarrow{#1#2},\overrightarrow{#3#4}\bigr\rangle}

\title{Sharp residual bounds for anchored iterations in CAT(0) spaces, with and without fixed points}
\author{Bogdan Dumitru\thanks{Faculty of Mathematics and
Computer Science, University of Bucharest, Romania.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $T$ be a nonexpansive mapping on a convex subset of a CAT(0) space.
We prove residual bounds for the iteration
$z_{k+1}=\frac{a}{a+k+1}u\oplus\frac{k+1}{a+k+1}T_\lambda z_k$,
where $z_0=u$, $a\ge1$, $0<\lambda\le1$, and
$T_\lambda z=(1-\lambda)z\oplus\lambda Tz$.
For a fixed point $p$, the bound is
$d(z_k,Tz_k)\le2(a+1)d(u,p)/(a+1+2\lambda k)$, and equality is
attained on the real line for each choice of the parameters and horizon.
The cases $a=1$ and $a=2$ include the ordinary Halpern and
Tikhonov--Mann schedules. For adaptive Halpern iteration, we obtain
$\varphi_{k+1}\ge\varphi_k+1$ and the sharp estimate
$d(h_k,Th_k)\le2d(u,p)/\varphi_k$.
For an arbitrary comparison point $p$, both estimates remain valid after
adding $d(p,Tp)$ to their right-hand sides. Thus the residuals converge
to $\inf_{p\in C}d(p,Tp)$ without assuming that a fixed point exists.
We also determine the optimal asymptotic constant at the averaged
points $T_\lambda z_k$ and give sharp improvements under a stronger
fixed-point inequality. The proofs use CAT(0) comparison and the
Cauchy--Schwarz inequality for the Berg--Nikolaev quasilinearization.
\end{abstract}

\section{Introduction and main results}

Let $(X,d)$ be a CAT(0) space, let $C\subseteq X$ be nonempty and convex,
and let $T\colon C\to C$ be nonexpansive:
$d(Tz,Tz')\le d(z,z')$ for $z,z'\in C$.
Fix an anchor $u\in C$. We study the residual $d(z,Tz)$ after a
prescribed number of anchored iterations. We do not assume that
$\Fix(T):=\{p\in C:Tp=p\}$ is nonempty unless this is stated.
The results include sharp fixed-point estimates and comparison bounds
that apply when $T$ has no fixed point.

Lieder~\cite{Lieder21} proved that ordinary Halpern iteration in Hilbert
spaces satisfies the sharp bound $2d(u,p)/(k+1)$ for a fixed point $p$.
General anchoring schedules in Hilbert spaces~\cite{LZLZ26} and
Tikhonov--Mann and adaptive Halpern iterations in CAT(0)
spaces~\cite{CKL23,CL25,PP26} also have quantitative residual estimates.

We determine the exact fixed-point bound for anchor weights
$a/(a+k+1)$, $a\ge1$, and give real-line equality examples.
For the iteration using $T$ without averaging,
our bound is $2(a+1)d(u,p)/(2k+a+1)$, whereas the step-size estimate
in~\cite{LZLZ26} gives $2a d(u,p)/(k+a)$ for the same schedule.
The improvement is strict for $a>1$ and $k>0$.
We also sharpen the adaptive CAT(0) estimate and give equality examples
for it. Subsection~\ref{sec:earlier-bounds} gives the detailed comparisons.

The common argument first bounds the squared residual by a difference
of squared distances from the anchor without using a fixed point.
An estimate at an arbitrary comparison point $p$ then
gives the fixed-point bound with the additional term $d(p,Tp)$.
Consequently, the residuals approach $\inf_{p\in C}d(p,Tp)$ even
when no fixed point exists. The fixed-point estimates are attained.
For the arbitrary-comparison estimates, our sharpness assertions
concern each coefficient separately, as explained in
Remark~\ref{rem:comparison-sharp}.

For $t\in[0,1]$, write $(1-t)b\oplus tc$ for the point at parameter $t$
on the geodesic from $b$ to $c$. For $0<\lambda\le1$, put
\begin{equation}\label{eq:Tlambda}
 T_\lambda z=(1-\lambda)z\oplus\lambda Tz.
\end{equation}
This mapping is nonexpansive, as proved in Lemma~\ref{lem:mann}.

\subsection{A family of anchoring schedules}

Let $a\ge1$ be real. Define
\begin{equation}\label{eq:family}
 z_0=u,\qquad y_k=T_\lambda z_k,\qquad
 z_{k+1}=\frac{a}{a+k+1}u\oplus\frac{k+1}{a+k+1}y_k
 \quad(k\ge0),
\end{equation}
and set
\begin{equation}\label{eq:kappa}
 \kappa_k=1+\frac{2\lambda k}{a+1}.
\end{equation}
The parameter $a$ controls the anchoring schedule, while $\lambda$
controls the averaging with $T$.

\begin{theorem}[Predetermined anchoring]\label{thm:family}
For the iteration~\eqref{eq:family}, every $p\in C$ and $k\ge0$ satisfy
\begin{equation}\label{eq:family-bound}
 d(y_k,Ty_k)\le d(z_k,Tz_k)
 \le d(p,Tp)+\frac{2d(u,p)}{\kappa_k}.
\end{equation}
In particular, if $p\in\Fix(T)$, then
\begin{equation}\label{eq:family-fixed}
 d(z_k,Tz_k)\le\frac{2(a+1)d(u,p)}{a+1+2\lambda k}.
\end{equation}
For each $a\ge1$, $\lambda\in(0,1]$ and $k\ge0$, equality
in~\eqref{eq:family-fixed} is attained by a nonexpansive self-map of
$\R$ with $u\ne p$. If $\lambda=1$, the same example attains this
bound at $y_k$ as well.
For each such $a,\lambda,k$, another nonexpansive self-map of $\R$,
with $p\in\Fix(T)$ and $u\ne p$, satisfies
\begin{equation}\label{eq:endpoint-lower}
 d(y_k,Ty_k)=\frac{2(a+1)d(u,p)}{a+1+2\lambda(k+a+1)}.
\end{equation}
\end{theorem}

Let $\rho_k(a,\lambda)$ be the supremum of
$d(y_k,Ty_k)/d(u,p)$ over the fixed-point data of the theorem with
$u\ne p$. Then
\begin{equation}\label{eq:endpoint-sandwich}
 \frac{2(a+1)}{a+1+2\lambda(k+a+1)}
 \le\rho_k(a,\lambda)
 \le\frac{2(a+1)}{a+1+2\lambda k},
\end{equation}
so
\begin{equation}\label{eq:endpoint-limit}
 \lim_{k\to\infty}k\rho_k(a,\lambda)=\frac{a+1}{\lambda}.
\end{equation}
The finite-horizon value at $y_k$ is determined by the theorem when
$\lambda=1$. We do not determine it for $\lambda<1$.
The mappings attaining the bounds may depend on the horizon and
parameters. For fixed $k>0$ and $\lambda$, the sharp bound
in~\eqref{eq:family-fixed} increases with $a$, so $a=1$ minimizes
this bound within the family~\eqref{eq:family}.
Remark~\ref{rem:a-necessary} shows why the hypothesis $a\ge1$ cannot
be dropped.

\subsection{Adaptive anchoring}

Define
\begin{equation}\label{eq:Phi}
 \Phi(z)=d(u,Tz)^2-d(u,z)^2\quad(z\in C).
\end{equation}
Starting from $h_0=u$, keep $h_{k+1}=h_k$ if $Th_k=h_k$.
Otherwise put
\begin{equation}\label{eq:adaptive}
 \varphi_k=\frac{\Phi(h_k)}{d(h_k,Th_k)^2},\qquad
 h_{k+1}=\frac1{\varphi_k+1}u\oplus\frac{\varphi_k}{\varphi_k+1}Th_k.
\end{equation}
He, Xu, Dong and Mei~\cite{HXDM24} introduced these adaptive
coefficients in Hilbert spaces. Pinto and Pischke~\cite{PP26} extended
the iteration to CAT(0) spaces. Section~\ref{sec:geometry} identifies
their expression for the coefficient with~\eqref{eq:adaptive}.

\begin{theorem}[Adaptive anchoring]\label{thm:adaptive}
The iteration~\eqref{eq:adaptive} is well defined without a fixed-point
assumption. If $Th_N\ne h_N$, then $\varphi_0=1$,
\begin{equation}\label{eq:phi-growth}
 \varphi_{k+1}\ge\varphi_k+1\quad(0\le k<N),
\end{equation}
and, for every $p\in C$,
\begin{equation}\label{eq:adaptive-bound}
 d(h_N,Th_N)\le d(p,Tp)+\frac{2d(u,p)}{\varphi_N}
 \le d(p,Tp)+\frac{2d(u,p)}{N+1}.
\end{equation}
If $p\in\Fix(T)$, both inequalities are equalities for a suitable
nonexpansive self-map of $\R$ with $u\ne p$, at each prescribed
$N\ge0$.
\end{theorem}

After the adaptive iteration reaches a fixed point, the subsequent
residuals are zero and no coefficient is assigned. This convention also
applies to statements involving $\varphi_N$ below.

\subsection{Minimal displacement}

The minimal displacement of $T$ is the number
\begin{equation}\label{eq:displacement}
 m(T)=\inf_{p\in C}d(p,Tp).
\end{equation}
An approximate fixed point exists at every positive accuracy when
$m(T)=0$, even if $\Fix(T)$ is empty. The comparison bounds above
also apply when $m(T)>0$.

\begin{corollary}\label{cor:displacement}
For the predetermined iteration~\eqref{eq:family},
\[
 \lim_{k\to\infty}d(z_k,Tz_k)
 =\lim_{k\to\infty}d(y_k,Ty_k)=m(T).
\]
For the adaptive iteration~\eqref{eq:adaptive},
$\lim_{k\to\infty}d(h_k,Th_k)=m(T)$.
If $p$ attains the infimum in~\eqref{eq:displacement}, then
\[
 0\le d(z_k,Tz_k)-m(T)\le\frac{2d(u,p)}{\kappa_k},
 \qquad
 0\le d(h_k,Th_k)-m(T)\le\frac{2d(u,p)}{k+1}.
\]
The first bound also holds with $y_k$ in place of $z_k$.
\end{corollary}

\begin{proof}
For each fixed $p\in C$, Theorems~\ref{thm:family} and
\ref{thm:adaptive} give a limit superior at most $d(p,Tp)$, since
$\kappa_k\to\infty$ and $\varphi_k\ge k+1$ before stopping.
Taking the infimum over $p$ gives a limit superior at most $m(T)$.
Every residual is at least $m(T)$. If the adaptive iteration stops,
then $T$ has a fixed point, $m(T)=0$, and the conclusion follows from
the stopping convention. Substituting a displacement minimizer in the
comparison bounds gives the rates.
\end{proof}

Neither completeness nor boundedness of $C$ is needed. Without a
displacement minimizer, the comparison estimates still hold for each
$p$, but a uniform rate towards $m(T)$ requires control of the distance
from $u$ to points with displacement close to $m(T)$.
Park and Ryu~\cite{PR23} study inconsistent fixed-point problems in
Hilbert spaces and give rates for residual vectors approaching an
infimal displacement vector $v$. When $p-Tp=v$ is attained,
their Theorem~8, applied with this $p$ for every $\varepsilon>0$, gives
$\|z_N-Tz_N\|-\|v\|\le4\|u-p\|/N$ for ordinary Halpern iteration,
the case $a=\lambda=1$ of~\eqref{eq:family}.
Corollary~\ref{cor:displacement} improves this scalar estimate to
$2\|u-p\|/(N+1)$ in Hilbert spaces and gives its metric analogue in
CAT(0) spaces. It makes no assertion about convergence of displacement
vectors and does not replace their vector-error estimates.

For ordinary Halpern iteration in Hilbert spaces, the comparison bound
\eqref{eq:family-bound} can also be deduced from Lieder's
inequality~\cite[(12)]{Lieder21}, whose derivation does not use a fixed
point. That inequality gives
$(N+1)\|z_N-Tz_N\|^2\le\Phi(z_N)$. Combining it with the radius
estimate $\|z_N-p\|\le\|u-p\|+N\|p-Tp\|/2$ gives the comparison
bound by Lemma~\ref{lem:endpoint}. Our theorems extend this argument to
CAT(0) spaces, the full anchoring family, and the adaptive rule.

Arbitrary-comparison estimates also occur in normed spaces.
For $a=2$ and $\lambda=1$, Wang and Atia~\cite[Lemma~G.1]{WA26}
prove, with the same anchor and initial point,
\[
 \|z_N-Tz_N\|\le\frac{8\|u-p\|}{N+3}+\frac43\|p-Tp\|.
\]
In Hilbert spaces, Theorem~\ref{thm:family} improves this bound to
$\|p-Tp\|+6\|u-p\|/(2N+3)$, and gives the same estimate in
CAT(0) spaces. The contribution here is the smaller comparison bound
under CAT(0) geometry and its extension to the full family and adaptive
iteration.

\subsection{The classical schedules and earlier bounds}\label{sec:earlier-bounds}

For $a=\lambda=1$, iteration~\eqref{eq:family} is the Halpern
iteration~\cite{Halpern67}
\begin{equation}\label{eq:halpern}
 g_0=u,\qquad
 g_{k+1}=\frac1{k+2}u\oplus\frac{k+1}{k+2}Tg_k.
\end{equation}
The fixed-point estimate is $d(g_N,Tg_N)\le2d(u,p)/(N+1)$.
Lieder~\cite[Theorem~2.1]{Lieder21} established this sharp bound in
Hilbert spaces. Theorem~\ref{thm:family} gives the same bound in
CAT(0) spaces. Earlier, Kohlenbach and Leu\c{s}tean~\cite[Corollary~6.3]{KL12}
obtained a rate of asymptotic regularity quadratic in $1/\varepsilon$
under a diameter bound. With a fixed point available, their boundedness
assumption can be met by restricting to
$C\cap\overline B(p,d(u,p))$.

Liu, Zhang, Liu and Zhang~\cite[Theorem~2.1]{LZLZ26} give a
stepsize rule for Halpern iteration in Hilbert spaces. For the
schedule~\eqref{eq:family} at $\lambda=1$, their estimate specializes
to $2a\|u-p\|/(N+a)$ for $N\ge1$.
Theorem~\ref{thm:family} gives the sharp value
$2(a+1)d(u,p)/(2N+a+1)$ in CAT(0) spaces.
The latter is strictly smaller when $a>1$ and $N>0$, since
$a(2N+a+1)-(a+1)(N+a)=(a-1)N$.

In general normed spaces, the sharp residual bound for~\eqref{eq:halpern}
on convex sets of diameter one is $H_{N+1}/(N+1)$, where
$H_j=\sum_{i=1}^j1/i$, as shown by Bravo, Champion and
Cominetti~\cite[Section~4]{BCC22} and Contreras and
Cominetti~\cite[Section~4.1]{CC23}.
More generally, Bravo, Champion and Cominetti~\cite{BCC22} give
minimax-tight bounds in normed spaces for every nondecreasing sequence
of weights on $T$, which covers the schedules~\eqref{eq:family} at
$\lambda=1$, as discussed in~\cite[Section~1.1]{BCL26}.
Bravo, Cominetti and Lee~\cite{BCL26} study minimax-optimal anchoring
in general normed spaces, including bounds normalized by the distance
to a fixed point~\cite[Proposition~6]{BCL26}. These normed-space results
use different geometric assumptions from Theorem~\ref{thm:family}.

The Tikhonov--Mann iteration with constant Mann parameter $\lambda$ is
\begin{equation}\label{eq:tm-full}
 w_n=(1-\beta_n)u\oplus\beta_n x_n,\qquad
 x_{n+1}=T_\lambda w_n,
 \qquad \beta_n=1-\min\{2/n,1\}\quad(n\ge1),
\end{equation}
with arbitrary $x_0\in C$ and $\beta_0\in[0,1]$ at the initial step.
Since $\beta_1=\beta_2=0$, the relevant part starts at $w_2=u$ and
\[
 w_{n+1}=\frac2{n+1}u\oplus\frac{n-1}{n+1}T_\lambda w_n\quad(n\ge2).
\]
Thus $a=2$, $z_k=w_{k+2}$ and $y_k=x_{k+3}$ in~\eqref{eq:family}.
For $p\in\Fix(T)$, Theorem~\ref{thm:family} gives
\begin{equation}\label{eq:tm-bound}
 d(x_{N+1},Tx_{N+1})\le d(w_N,Tw_N)
 \le\frac{6d(u,p)}{3+2\lambda(N-2)}\quad(N\ge2).
\end{equation}
The bound at $w_N$ is sharp for all parameters. At $x_{N+1}$ it is
sharp for $\lambda=1$, and the asymptotic constant is $3/\lambda$ for
all $\lambda\in(0,1]$.

Cheval, Kohlenbach and Leu\c{s}tean~\cite[Proposition~4.10]{CKL23}
proved $d(x_n,Tx_n)\le8K/(\lambda n)$ in $W$-hyperbolic spaces,
where $K\ge\max\{d(x_0,p),d(u,p)\}$.
For the common normalization $K=d(u,p)$, the asymptotic constant at
$x_{N+1}$ improves from $8/\lambda$ to $3/\lambda$.
Their Proposition~4.7 concerns the associated modified Halpern
iteration of the $w_n$.
At $\lambda=1$, Cheval and Leu\c{s}tean~\cite[Proposition~3.3 and
Corollary~3.4]{CL25} give $d(w_N,Tw_N)\le8K/(N+1)$ after shifting
their index and choosing initial point $u$.
The schedule $\min\{2/n,1\}$ and the constant eight go back to
Sabach and Shtern~\cite[Lemma~5]{SS17}, who proved the corresponding
estimate in Euclidean spaces for their sequential averaging method.
A constant contraction in their method gives a constant anchor.
Colao and Foglia~\cite[Theorem~4.11]{FC26} obtain the same bound in
complete CAT(0) spaces with constant anchor.

For adaptive anchoring, He, Xu, Dong and Mei~\cite[Lemma~3.1 and
Theorem~3.2]{HXDM24} proved in Hilbert spaces that
$\varphi_{k+1}\ge\varphi_k+1$ and
$d(h_N,Th_N)\le2d(u,p)/(\varphi_{N-1}+1)$ for $N\ge1$.
They denote the coefficient computed at $h_{k-1}$ by $\varphi_k$, so
our index is shifted by one. In CAT(0) spaces, Pinto and
Pischke~\cite[Lemma~3.1 and Theorem~3.3]{PP26} proved
$\varphi_{k+1}>\varphi_k\ge k+1$ and
\begin{equation}\label{eq:pp}
 d(h_N,Th_N)\le\frac{4d(u,p)}{\varphi_{N-1}}
 \le\frac{8d(u,p)}{\varphi_{N-1}+1}\le\frac{8d(u,p)}{N+1}.
\end{equation}
Theorem~\ref{thm:adaptive} recovers the Hilbert estimates in CAT(0)
spaces and improves the latter two bounds by a factor of four.
Pinto and Pischke ask whether their adaptive estimate and the
Halpern-type estimate in~\cite{CKL23} are optimal. Theorems~\ref{thm:family}
and~\ref{thm:adaptive} improve these bounds and give equality examples
for the improved fixed-point estimates.

The proofs establish $\Phi(z)\ge\kappa d(z,Tz)^2$ with $\kappa>0$
in two ways. For predetermined schedules, an estimate on consecutive
increments gives the inequality with $\kappa=\kappa_k$. For adaptive
anchoring, the definition of $\varphi_k$ gives equality, and the proof
controls the growth of this coefficient. In each case, a comparison
estimate at an arbitrary point $p$ converts the inequality into a
residual bound.

\section{Geometric estimates}\label{sec:geometry}

A CAT(0) space is a geodesic metric space in which distances between
points on the sides of a geodesic triangle do not exceed the
corresponding distances in its Euclidean comparison triangle.
We use the squared-distance form of this comparison
inequality~\cite[Chapter~II.1]{BH99}:
\begin{equation}\label{eq:cn}
 d\bigl(z,(1-t)b\oplus tc\bigr)^2
 \le(1-t)d(z,b)^2+td(z,c)^2-t(1-t)d(b,c)^2
 \quad(0\le t\le1).
\end{equation}
The geodesic identities are
\begin{equation}\label{eq:geodesic}
 d\bigl(b,(1-t)b\oplus tc\bigr)=t\,d(b,c),\qquad
 d\bigl(c,(1-t)b\oplus tc\bigr)=(1-t)d(b,c).
\end{equation}
The triangle inequality gives
$d(b,c)\ge|d(z,b)-d(z,c)|$.
Substitution in~\eqref{eq:cn}, followed by taking square roots, gives
\begin{equation}\label{eq:convex}
 d\bigl(z,(1-t)b\oplus tc\bigr)
 \le(1-t)d(z,b)+td(z,c).
\end{equation}

The Berg--Nikolaev quasilinearization~\cite{BN08} is
\begin{equation}\label{eq:ql}
 \ql{b}{c}{e}{f}
 =\frac12\bigl(d(b,f)^2+d(c,e)^2-d(b,e)^2-d(c,f)^2\bigr).
\end{equation}
In a Hilbert space this expression equals $\langle c-b,f-e\rangle$.
In a CAT(0) space it satisfies the Cauchy--Schwarz inequality
\begin{equation}\label{eq:cs}
 \ql{b}{c}{e}{f}\le d(b,c)d(e,f).
\end{equation}

For a nonfixed adaptive iterate, the definition~\eqref{eq:ql} gives
\[
 \varphi_k=1+
 \frac{2\ql{Th_k}{h_k}{h_k}{u}}{d(h_k,Th_k)^2}.
\]
This is the coefficient used by Pinto and Pischke~\cite{PP26}.

\begin{lemma}\label{lem:mann}
The mapping $T_\lambda$ is nonexpansive, and
\begin{equation}\label{eq:residual-transfer}
 d(T_\lambda z,T(T_\lambda z))\le d(z,Tz)\quad(z\in C).
\end{equation}
\end{lemma}

\begin{proof}
For $b,c,e,f\in X$, put $\xi=(1-t)b\oplus tc$ and
$\xi'=(1-t)e\oplus tf$. Apply~\eqref{eq:cn} first at $\xi$, with
comparison point $\xi'$, then at $\xi'$, with comparison points $b,c$.
Substitution gives
\[
\begin{aligned}
 d(\xi,\xi')^2\le{}&(1-t)^2d(b,e)^2+t^2d(c,f)^2
 +t(1-t)\bigl(d(b,f)^2+d(c,e)^2\bigr)\\
 &-t(1-t)\bigl(d(b,c)^2+d(e,f)^2\bigr).
\end{aligned}
\]
By~\eqref{eq:ql} and~\eqref{eq:cs},
$d(b,f)^2+d(c,e)^2\le d(b,e)^2+d(c,f)^2+2d(b,c)d(e,f)$.
Hence
\[
 d(\xi,\xi')^2\le(1-t)d(b,e)^2+td(c,f)^2
 -t(1-t)\bigl(d(b,c)-d(e,f)\bigr)^2.
\]
Taking $c=Tb$, $f=Te$, $t=\lambda$ and using nonexpansiveness of $T$
proves nonexpansiveness of $T_\lambda$.
For $y=T_\lambda z$, the triangle inequality gives
\[
 d(y,Ty)\le d(y,Tz)+d(Tz,Ty)
 \le(1-\lambda)d(z,Tz)+d(z,y)=d(z,Tz).
\qedhere
\]
\end{proof}

To obtain a residual bound from a lower bound on $\Phi(z)$, we compare
distances from the anchor with distances from a point $p$.
If $p$ is not fixed, the resulting estimate also involves $d(p,z)$.
We will control this distance using the recurrence of each iteration.

\begin{lemma}\label{lem:endpoint}
Let $p,z\in C$, $D=d(u,p)$, $\delta=d(p,Tp)$, and $r=d(z,Tz)$.
Then
\begin{equation}\label{eq:endpoint}
 \Phi(z)\le2Dr+2\delta\,d(p,z)+\delta^2.
\end{equation}
Suppose $\kappa>0$ and
\begin{equation}\label{eq:anchored-radius}
 \kappa r^2\le\Phi(z),\qquad
 d(p,z)\le D+\frac{\kappa-1}{2}\delta.
\end{equation}
Then $r\le\delta+2D/\kappa$.
If $p\in\Fix(T)$, the radius assumption can be omitted and any
$\kappa>0$ with $\kappa r^2\le\Phi(z)$ gives $r\le2D/\kappa$.
\end{lemma}

\begin{proof}
The definition of quasilinearization gives
\[
 \Phi(z)=2\ql{u}{p}{z}{Tz}+d(p,Tz)^2-d(p,z)^2.
\]
Since $d(p,Tz)\le\delta+d(p,z)$, inequality~\eqref{eq:cs} proves
\eqref{eq:endpoint}. Under~\eqref{eq:anchored-radius}, it follows that
\[
 \kappa r^2\le2Dr+2D\delta+\kappa\delta^2,
 \qquad
 (r+\delta)(\kappa r-\kappa\delta-2D)\le0.
\]
If $r+\delta>0$, division proves the result. If $r=\delta=0$,
the result is immediate. When $p$ is a fixed point,~\eqref{eq:endpoint}
reduces to $\Phi(z)\le2Dr$, without a radius assumption.
\end{proof}

\section{The bound for the family of schedules}

Recall that $y_k=T_\lambda z_k$ and that $T_\lambda$ is nonexpansive
by Lemma~\ref{lem:mann}. For $k\ge1$, define
\[
 A_k=d(u,y_{k-1})^2,\qquad S_k=d(y_{k-1},y_k)^2.
\]
The estimate below controls the squared increment $S_k$ by the squared
distance $A_k$ from the anchor. We will use it to bound $d(z_k,y_k)$
through the triangle inequality and then obtain a lower bound for
$\Phi(z_k)$ in terms of the squared residual. Neither step requires a
fixed point.

\begin{lemma}\label{lem:family-increment}
The iterates~\eqref{eq:family} satisfy
\begin{equation}\label{eq:family-increment}
 S_k\le\frac{A_k}{(a+k)^2}\quad(k\ge1).
\end{equation}
\end{lemma}

\begin{proof}
Since $z_0=u$ and
$z_1=\frac{a}{a+1}u\oplus\frac1{a+1}y_0$, nonexpansiveness gives
\[
 S_1=d(T_\lambda z_0,T_\lambda z_1)^2
 \le d(u,z_1)^2=\frac{A_1}{(a+1)^2}.
\]
Let $k\ge2$ and assume~\eqref{eq:family-increment} at $k-1$.
Apply~\eqref{eq:cn} to
$z_k=\frac{a}{a+k}u\oplus\frac{k}{a+k}y_{k-1}$ with comparison point
$z_{k-1}$, and use nonexpansiveness of $T_\lambda$:
\[
 S_k\le d(z_{k-1},z_k)^2
 \le\frac{a}{a+k}d(u,z_{k-1})^2
 +\frac{k}{a+k}d(z_{k-1},y_{k-1})^2
 -\frac{ak}{(a+k)^2}A_k.
\]
The geodesic identities and another application of~\eqref{eq:cn} give
\[
\begin{aligned}
 d(u,z_{k-1})^2&=\frac{(k-1)^2}{(a+k-1)^2}A_{k-1},\\
 d(z_{k-1},y_{k-1})^2
 &\le\frac{a}{a+k-1}A_k+\frac{k-1}{a+k-1}S_{k-1}
 -\frac{a(k-1)}{(a+k-1)^2}A_{k-1}.
\end{aligned}
\]
Substitution yields
\begin{equation}\label{eq:family-two-cn}
\begin{split}
 S_k\le{}&-\frac{a(k-1)}{(a+k)(a+k-1)^2}A_{k-1}
 +\frac{ak}{(a+k)^2(a+k-1)}A_k\\
 &+\frac{k(k-1)}{(a+k)(a+k-1)}S_{k-1}.
\end{split}
\end{equation}
The coefficient of $S_{k-1}$ is nonnegative. The induction hypothesis
therefore gives
\begin{equation}\label{eq:family-induction}
 S_k\le\frac{ak}{(a+k)^2(a+k-1)}A_k
 -\frac{(a-1)(k-1)}{(a+k-1)^3}A_{k-1}.
\end{equation}
By the triangle inequality and the same induction hypothesis,
\[
 \sqrt{A_k}\le\sqrt{A_{k-1}}+\sqrt{S_{k-1}}
 \le\frac{a+k}{a+k-1}\sqrt{A_{k-1}}.
\]
Thus $A_{k-1}\ge\frac{(a+k-1)^2}{(a+k)^2}A_k$.
Since $a\ge1$, its coefficient in~\eqref{eq:family-induction} is
nonpositive. Consequently,
\[
 S_k\le
 \frac{ak-(a-1)(k-1)}{(a+k)^2(a+k-1)}A_k
 =\frac{A_k}{(a+k)^2}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:family-anchored}
The iterates~\eqref{eq:family} satisfy
\begin{equation}\label{eq:family-anchored}
 \left(1+\frac{2\lambda k}{a+1}\right)d(z_k,Tz_k)^2
 \le d(u,Tz_k)^2-d(u,z_k)^2\quad(k\ge0).
\end{equation}
No fixed point is needed for this inequality.
\end{lemma}

\begin{proof}
For $k=0$, both sides equal $d(u,Tu)^2$.
Let $k\ge1$ and put $R_k=d(z_k,Tz_k)^2$.
Recall that $A_k=d(u,y_{k-1})^2$ and $A_{k+1}=d(u,y_k)^2$.
The geodesic identities, Lemma~\ref{lem:family-increment}, and the
triangle inequality give
\[
 \lambda\sqrt{R_k}=d(z_k,y_k)
 \le d(z_k,y_{k-1})+d(y_{k-1},y_k)
 \le\frac{a+1}{a+k}\sqrt{A_k}.
\]
Since $(a-1)/(a+1)\ge0$, we can multiply the squared preceding bound
by this factor and add~\eqref{eq:family-increment} to obtain
\begin{equation}\label{eq:family-RS}
 S_k+\frac{a-1}{a+1}\lambda^2R_k
 \le\frac{a^2}{(a+k)^2}A_k.
\end{equation}
Apply~\eqref{eq:cn} at $z_k$ with comparison point $y_k$:
\[
 \lambda^2R_k\le\frac{a}{a+k}A_{k+1}
 +\frac{k}{a+k}S_k-\frac{ak}{(a+k)^2}A_k.
\]
Using $d(u,z_k)^2=\frac{k^2}{(a+k)^2}A_k$ and rearranging, we obtain
\begin{equation}\label{eq:family-A}
\begin{aligned}
 A_{k+1}-d(u,z_k)^2-\frac{a+1+2k}{a+1}\lambda^2R_k
 &\ge\frac{k}{a}\left(
 \frac{a^2}{(a+k)^2}A_k-S_k-\frac{a-1}{a+1}\lambda^2R_k\right)\\
 &\ge0.
\end{aligned}
\end{equation}
The last inequality is~\eqref{eq:family-RS}.
Finally, apply~\eqref{eq:cn} at
$y_k=(1-\lambda)z_k\oplus\lambda Tz_k$ with comparison point $u$:
\[
 A_{k+1}\le(1-\lambda)d(u,z_k)^2+\lambda d(u,Tz_k)^2
 -\lambda(1-\lambda)R_k.
\]
Together with~\eqref{eq:family-A}, this gives
\[
 \lambda\bigl(d(u,Tz_k)^2-d(u,z_k)^2\bigr)
 \ge\lambda\left(\frac{a+1+2k}{a+1}\lambda+1-\lambda\right)R_k.
\]
Divide by $\lambda>0$ and use
$\frac{a+1+2k}{a+1}\lambda+1-\lambda=1+\frac{2\lambda k}{a+1}$.
\end{proof}

Lemma~\ref{lem:family-anchored} provides the first inequality
in~\eqref{eq:anchored-radius}. To apply Lemma~\ref{lem:endpoint}
at an arbitrary comparison point, we also need the radius estimate.

\begin{lemma}\label{lem:family-radius}
For every $p\in C$, the iterates satisfy
\begin{equation}\label{eq:family-radius}
 d(p,z_k)\le d(u,p)+\frac{\lambda k}{a+1}d(p,Tp)
 \quad(k\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Put $D=d(u,p)$ and $\delta=d(p,Tp)$. By~\eqref{eq:convex} and
nonexpansiveness,
$d(p,y_k)\le d(p,z_k)+\lambda\delta$.
The claimed bound holds at $z_0=u$. If it holds at $k$, then
\[
\begin{aligned}
 d(p,z_{k+1})
 &\le\frac{a}{a+k+1}D
 +\frac{k+1}{a+k+1}\bigl(d(p,z_k)+\lambda\delta\bigr)\\
 &\le D+\frac{k+1}{a+k+1}
       \left(\frac{\lambda k}{a+1}+\lambda\right)\delta
 =D+\frac{\lambda(k+1)}{a+1}\delta.
\end{aligned}
\]
This completes the induction.
\end{proof}

\begin{proof}[Proof of the bounds in Theorem~\ref{thm:family}]
Lemmas~\ref{lem:family-anchored} and~\ref{lem:family-radius} give
\eqref{eq:anchored-radius} with $z=z_k$ and
$\kappa=\kappa_k=1+2\lambda k/(a+1)$.
Lemma~\ref{lem:endpoint} proves the comparison bound for $z_k$.
The residual transfer~\eqref{eq:residual-transfer} gives the bound
for $y_k$. If $p$ is a fixed point, $d(p,Tp)=0$, yielding
\eqref{eq:family-fixed}. Proposition~\ref{prop:sharp} proves the
sharpness assertions and the lower bound~\eqref{eq:endpoint-lower}.
\end{proof}

\section{Adaptive anchoring and the Halpern potential}\label{sec:adaptive-proof}

The adaptive rule chooses its coefficient from the current residual
and $\Phi$. To prove that the rule remains well defined, we need to
control the same quantities after one step. The following inequality
does so without a comparison point or a fixed-point assumption.

\begin{lemma}\label{lem:step}
Let $z\in C$, $t\in[0,1]$, $s=1-t$, and $z^+=tu\oplus sTz$.
Then
\begin{equation}\label{eq:step}
 d(z^+,Tz^+)^2-t\Phi(z^+)
 \le s\bigl(s\,d(z,Tz)^2-t\Phi(z)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Put $v=Tz$ and $v^+=Tz^+$. Apply~\eqref{eq:cn} at $z^+$ with
comparison point $v^+$, and use nonexpansiveness:
\[
 d(z^+,v^+)^2
 \le t\,d(u,v^+)^2+s\,d(z,z^+)^2-ts\,d(u,v)^2.
\]
A second comparison, at $z^+$ with comparison point $z$, gives
\[
 d(z,z^+)^2\le t\,d(u,z)^2+s\,d(z,v)^2-ts\,d(u,v)^2.
\]
Substitution yields
\[
 d(z^+,v^+)^2\le t\,d(u,v^+)^2+ts\,d(u,z)^2+s^2d(z,v)^2
 -ts(1+s)d(u,v)^2.
\]
Since $d(u,z^+)^2=s^2d(u,v)^2$, replace $d(u,v^+)^2$ by
$\Phi(z^+)+s^2d(u,v)^2$. The coefficient of $d(u,v)^2$
becomes $ts^2-ts(1+s)=-ts$, proving~\eqref{eq:step}.
\end{proof}

\begin{proof}[Proof of the bounds in Theorem~\ref{thm:adaptive}]
If $Tu=u$, the iteration stops at its initial point. Otherwise,
$\Phi(h_0)=d(u,Tu)^2$ gives $\varphi_0=1$.
Suppose a nonfixed iterate $h_k$ is defined and $\varphi_k\ge1$.
Then $t=1/(\varphi_k+1)$ belongs to $(0,1)$, so $h_{k+1}$ is
defined. If $h_{k+1}$ is fixed, the stopping rule applies. Otherwise
Lemma~\ref{lem:step}, with $s=t\varphi_k$, gives
\[
 d(h_{k+1},Th_{k+1})^2
 \le\frac{\Phi(h_{k+1})}{\varphi_k+1}.
\]
Division by the positive squared residual gives
$\varphi_{k+1}\ge\varphi_k+1$. This proves well-definedness and
$\varphi_k\ge k+1$ at all nonfixed iterates.

Fix $p\in C$ and put $D=d(u,p)$, $\delta=d(p,Tp)$.
We claim that, whenever $h_k$ is not fixed,
\begin{equation}\label{eq:adaptive-radius}
 d(p,h_k)\le D+\frac{\varphi_k-1}{2}\delta.
\end{equation}
The assertion holds at $k=0$. If both $h_k,h_{k+1}$ are nonfixed,
convexity~\eqref{eq:convex} and nonexpansiveness give
\[
\begin{aligned}
 d(p,h_{k+1})
 &\le\frac{D}{\varphi_k+1}
 +\frac{\varphi_k}{\varphi_k+1}\bigl(d(p,h_k)+\delta\bigr)\\
 &\le D+\frac{\varphi_k}{2}\delta
 \le D+\frac{\varphi_{k+1}-1}{2}\delta.
\end{aligned}
\]
At a nonfixed $h_N$, the identity
$\Phi(h_N)=\varphi_Nd(h_N,Th_N)^2$, together with
\eqref{eq:adaptive-radius}, meets the hypotheses of
Lemma~\ref{lem:endpoint}. It gives the first bound
in~\eqref{eq:adaptive-bound}, and $\varphi_N\ge N+1$ gives the second.
Equality examples are given in Proposition~\ref{prop:sharp}.
\end{proof}

The same step inequality gives a decreasing potential for ordinary
Halpern iteration. We include it to relate the adaptive proof to
Lieder's Hilbert-space argument and to handle an arbitrary initial point.
For the recurrence in~\eqref{eq:halpern}, define
\begin{equation}\label{eq:potential}
 \Psi_k=(k+1)^2d(g_k,Tg_k)^2-(k+1)\Phi(g_k).
\end{equation}
Applying Lemma~\ref{lem:step} with $t=1/(k+2)$ and multiplying by
$(k+2)^2$ gives $\Psi_{k+1}\le\Psi_k$.
If $g_0=u$, then $\Psi_0=0$, so
$(N+1)d(g_N,Tg_N)^2\le\Phi(g_N)$.
In Hilbert spaces the potential equals
\[
 k(k+1)\|g_k-Tg_k\|^2+
 2(k+1)\langle g_k-Tg_k,g_k-u\rangle,
\]
the expression appearing in Lieder's inequality~(12)~\cite{Lieder21}.

\begin{proposition}[An arbitrary initial point]\label{prop:initial}
Suppose $p\in\Fix(T)$, let $g_0\in C$ be arbitrary, and use the
recurrence $g_{k+1}=u/(k+2)\oplus((k+1)/(k+2))Tg_k$.
Put $D=d(u,p)$ and $E_0=d(g_0,Tg_0)^2-\Phi(g_0)$. Then
$D^2+E_0\ge0$ and
\begin{equation}\label{eq:initial}
 d(g_N,Tg_N)\le\frac{D+\sqrt{D^2+E_0}}{N+1}.
\end{equation}
For adaptive iteration starting at an arbitrary nonfixed $h_0$ with
$\varphi_0>0$, the nonfixed iterates satisfy
\begin{equation}\label{eq:adaptive-initial}
 \varphi_{k+1}\ge\varphi_k+1,\qquad
 d(h_N,Th_N)\le\frac{2D}{\varphi_N}
 \le\frac{2D}{\varphi_0+N}.
\end{equation}
\end{proposition}

\begin{proof}
The fixed-point case of Lemma~\ref{lem:endpoint} gives
$\Phi(g_0)\le2D r_0$, where $r_0=d(g_0,Tg_0)$.
Thus $E_0\ge(r_0-D)^2-D^2$. Potential decrease gives
\[
 (N+1)^2d(g_N,Tg_N)^2
 -2D(N+1)d(g_N,Tg_N)\le E_0.
\]
Completing the square gives
$((N+1)d(g_N,Tg_N)-D)^2\le D^2+E_0$, so taking square roots
proves~\eqref{eq:initial}.
For adaptive iteration, the proof of coefficient growth above uses
$h_0=u$ only to obtain $\varphi_0=1$. Starting instead from
$\varphi_0>0$ gives the same induction and
$\varphi_N\ge\varphi_0+N$. The fixed-point endpoint bound, which
does not require a radius estimate, proves~\eqref{eq:adaptive-initial}.
\end{proof}

He and Dong~\cite[Section~3]{HD26} study distinct anchors and initial
points in Hilbert spaces. The second statement recovers their adaptive
estimate in CAT(0) spaces after shifting the coefficient index.
The comparison bound at an arbitrary point in Theorem~\ref{thm:adaptive}
assumes $h_0=u$. For other initial points, Proposition~\ref{prop:initial}
retains the fixed-point assumption.

\section{Equality examples}\label{sec:sharpness}

For $q>0$, define
\begin{equation}\label{eq:extremizer}
 V_q(t)=\frac q2-\left|t+\frac q2\right|
 =\begin{cases}t+q,&t\le-q/2,\\-t,&t\ge-q/2.\end{cases}
\end{equation}
This mapping is nonexpansive by the reverse triangle inequality and
fixes zero. We take $u=-1$ and $p=0$, so $d(u,p)=1$.
For ordinary Halpern, the mapping agrees on the evaluated orbit with
Lieder's real-line example~\cite[Example~3.1]{Lieder21}.

\begin{proposition}\label{prop:sharp}
The equality assertions in Theorems~\ref{thm:family} and
\ref{thm:adaptive}, including~\eqref{eq:endpoint-lower}, hold.
\end{proposition}

\begin{proof}
Fix $a\ge1$, $\lambda\in(0,1]$ and a horizon $K\ge0$.
To attain the bound at $z_K$, we choose $q$ so that $z_K=-q/2$,
the point where the two affine pieces meet. For the lower example at
$y_K$, we instead place $y_K$ at this point. The respective choices are
\[
 q=\frac{2(a+1)}{a+1+2\lambda K}
 \quad\text{or}\quad
 q=\frac{2(a+1)}{a+1+2\lambda(K+a+1)}.
\]
Both choices have $q\le2$. As long as the points $z_j$ remain
at or to the left of $-q/2$, the orbit~\eqref{eq:family} has the form
\begin{equation}\label{eq:family-orbit}
 z_j=-1+\frac{\lambda j q}{a+1},\qquad
 y_j=-1+\frac{\lambda(j+a+1)q}{a+1}
 \quad(0\le j\le K).
\end{equation}
To verify this, $z_0=-1$ and $V_qz_0=z_0+q$ give the formula for
$y_0=z_0+\lambda q$. If the formula holds at $j<K$, then
\[
 z_{j+1}=-\frac{a}{a+j+1}
 +\frac{j+1}{a+j+1}
 \left(-1+\frac{\lambda(j+a+1)q}{a+1}\right)
 =-1+\frac{\lambda(j+1)q}{a+1}.
\]
For either choice of $q$, the proposed points satisfy
$z_j\le z_K\le-q/2$ for $0\le j\le K$. Therefore
$V_qz_j=z_j+q$ throughout, justifying the induction.

With the first choice, $z_K=-q/2$ and $V_qz_K=q/2$, so
$d(z_K,V_qz_K)=q$. At $\lambda=1$, also $y_K=q/2$ and
$V_qy_K=-q/2$, giving the same residual at $y_K$.
With the second choice, $y_K=-q/2$, so
$d(y_K,V_qy_K)=q$. This proves the family assertions.

For adaptive iteration, fix $N\ge0$ and set $q=2/(N+1)$.
We claim that $h_j=-1+jq/2$ and $\varphi_j=j+1$ for
$0\le j\le N$. These points satisfy $h_j\le-q/2$, and hence
\[
 \Phi(h_j)=\left(\frac{jq}{2}+q\right)^2
 -\left(\frac{jq}{2}\right)^2=(j+1)q^2,
 \qquad d(h_j,V_qh_j)^2=q^2.
\]
Thus the adaptive step uses coefficient $1/(j+2)$ and generates
$h_{j+1}=-1+(j+1)q/2$ by the same induction as the case
$a=\lambda=1$ above. At $N$, both bounds equal $q$.
\end{proof}

\begin{remark}[The comparison-point coefficients]\label{rem:comparison-sharp}
The coefficient one on $d(p,Tp)$ in the comparison bounds cannot be
decreased: take a translation $T(t)=t+c$ on $\R$, with $c>0$, and
choose $p=u$. Every residual is $c$ and $d(u,p)=0$.
The coefficients of $d(u,p)$ are forced by the fixed-point examples
above. These observations establish separate sharpness of the two
coefficients. They do not determine the worst-case residual for
prescribed positive values of both $d(u,p)$ and $d(p,Tp)$.
\end{remark}

\section{A stronger fixed-point inequality}\label{sec:stronger}

Suppose $p\in\Fix(T)$ and, for some $\sigma\ge0$, the mapping
satisfies
\begin{equation}\label{eq:stronger}
 d(p,Tz)^2\le d(p,z)^2-\sigma d(z,Tz)^2\quad(z\in C).
\end{equation}
Nonexpansiveness remains an assumption. When $\sigma=0$, the
inequality follows from that assumption and $Tp=p$.

\begin{proposition}\label{prop:stronger}
Under~\eqref{eq:stronger}, the predetermined and adaptive iterates
starting from $u$ satisfy, respectively, with the adaptive bound
understood at nonfixed iterates,
\begin{equation}\label{eq:stronger-bound}
 d(z_k,Tz_k)\le\frac{2d(u,p)}{\kappa_k+\sigma},\qquad
 d(h_N,Th_N)\le\frac{2d(u,p)}{\varphi_N+\sigma}.
\end{equation}
Both bounds are sharp for each choice of the parameters and horizon
within the class of nonexpansive mappings satisfying~\eqref{eq:stronger}.
The first upper bound also holds for $d(y_k,Ty_k)$, without an assertion
of sharpness at $y_k$.
\end{proposition}

\begin{proof}
The endpoint identity and~\eqref{eq:stronger} give
$\Phi(z)\le2d(u,p)d(z,Tz)-\sigma d(z,Tz)^2$.
Combining this with the corresponding anchored lower bounds proves
\eqref{eq:stronger-bound}. Lemma~\ref{lem:mann} transfers the family
bound to $y_k$.

For sharpness, put $c=(\sigma-1)/(\sigma+1)$ and, for $q>0$, define
\begin{equation}\label{eq:stronger-map}
 F_{q,\sigma}(t)=\min\{t+q,ct\}.
\end{equation}
The two affine pieces meet at $b=-(\sigma+1)q/2$.
Since the pieces meet and their slopes belong to $[-1,1]$,
$F_{q,\sigma}$ is nonexpansive. Also $F_{q,\sigma}(0)=0$.
For $t\ge b$, the identity $c^2+\sigma(1-c)^2=1$ proves
\eqref{eq:stronger} with equality. For $t\le b$, the same condition is
\[
 t^2-(t+q)^2-\sigma q^2
 =-2qt-(1+\sigma)q^2\ge0.
\]

Fix a family horizon $K$ and choose $q=2/(\kappa_K+\sigma)$.
For $u=-1,p=0$, the orbit is
$z_j=-1+\lambda jq/(a+1)$ through $j=K$ and has $z_K=b$.
The points $z_j$ lie on the translation piece, so the verification
of~\eqref{eq:family-orbit} applies. The terminal residual is $q$.
For adaptive iteration, choosing $q=2/(N+1+\sigma)$ gives
$h_j=-1+jq/2$ and $\varphi_j=j+1$ through $N$, with $h_N=b$.
The coefficient calculation in Proposition~\ref{prop:sharp} applies
unchanged. This gives equality in the adaptive estimate.
\end{proof}

\begin{remark}[Averaged mappings]\label{rem:averaged}
Let $p\in\Fix(T)$ and $0<\lambda\le1$. Comparison~\eqref{eq:cn} at
$T_\lambda z$ with comparison point $p$, nonexpansiveness of $T$, and
$d(z,T_\lambda z)=\lambda d(z,Tz)$ give
\[
 d(p,T_\lambda z)^2\le d(p,z)^2-\lambda(1-\lambda)d(z,Tz)^2
 =d(p,z)^2-\frac{1-\lambda}{\lambda}d(z,T_\lambda z)^2 .
\]
Thus $T_\lambda$ satisfies~\eqref{eq:stronger} with
$\sigma=(1-\lambda)/\lambda$. Iteration~\eqref{eq:family} is the
iteration with Mann parameter one for the mapping $T_\lambda$, so
Proposition~\ref{prop:stronger} yields
\[
 \lambda d(z_k,Tz_k)=d(z_k,T_\lambda z_k)
 \le\frac{2d(u,p)}{1+\frac{2k}{a+1}+\frac{1-\lambda}{\lambda}}
 =\frac{2\lambda d(u,p)}{\kappa_k}.
\]
This is~\eqref{eq:family-fixed}. For fixed points, the dependence on
$\lambda$ in Theorem~\ref{thm:family} therefore follows from the case
$\lambda=1$. The equality examples agree as well: the averaged
mapping of $V_q$ is $F_{\lambda q,\sigma}$. The same reduction applied
to an arbitrary comparison point gives only
$d(p,Tp)+2d(u,p)/(\lambda+2\lambda k/(a+1))$, which is weaker
than~\eqref{eq:family-bound} when $\lambda<1$ and $u\ne p$.
\end{remark}

At $\sigma=1$, the ordinary Halpern estimate becomes
$2d(u,p)/(N+2)$. The example is $F_{q,1}(t)=\min\{t+q,0\}$,
a firmly nonexpansive real-line mapping. It is also a proximal mapping:
it minimizes $f(s)+\tfrac12(s-t)^2$, where
$f(s)=-qs$ for $s\le0$ and $f(s)=+\infty$ otherwise.

\section{Oracle optimality of ordinary Halpern iteration}\label{sec:oracle}

The real-line examples establish sharpness for the specified schedules.
A lower bound of Park and Ryu~\cite[Theorem~4.6]{PR22} gives a stronger
interpretation for ordinary Halpern iteration. We use their
deterministic oracle model: starting from $v_0=u$, the point $v_N$ is
determined by the previous oracle values $v_j-Tv_j$, $0\le j<N$.
The reported iterate is the next query point, so $v_N$ is formed
after $N$ evaluations of $T$. Computing its terminal residual requires
an additional evaluation, which is not included in this count.

For every such method and $N\ge1$, Park and Ryu construct a
nonexpansive mapping in a Euclidean space of dimension at least $2N$
with a fixed point $p$ and
\[
 \|v_N-Tv_N\|\ge\frac{2\|u-p\|}{N+1}.
\]
Their construction permits a prescribed positive value of $\|u-p\|$.
Euclidean spaces are CAT(0). Consider a deterministic method for
CAT(0) spaces whose $N$th iterate, when the space is Euclidean, is
determined by $u$ and the values of $T$ at its earlier iterates.
The schedules~\eqref{eq:family} and the adaptive
iteration~\eqref{eq:adaptive} are of this kind. No such method has
a uniform bound smaller than that of Theorem~\ref{thm:family} at
$a=\lambda=1$.
This conclusion concerns the class of CAT(0) spaces with no dimension
restriction and the stated oracle access to $T$. It does not assert
an optimality result for randomized methods or methods with additional
information about $T$.

\begin{remark}[The hypothesis $a\ge1$]\label{rem:a-necessary}
For $\lambda=1$ and every $a>0$, iteration~\eqref{eq:family} is a
deterministic method in this oracle model. If $0<a<1$ and $N\ge1$,
then $2(a+1)/(a+1+2N)<2/(N+1)$, so the lower bound shows that
\eqref{eq:family-fixed} fails at $k=N$ for some nonexpansive mapping
of a Euclidean space. For an explicit example, let $T$ be the
rotation of $\R^2$ by a right angle about $p=0$, and take
$u=(1,0)$, $a=1/2$. Then $z_1=(1/3,2/3)$, $Tz_1=(-2/3,1/3)$ and
$d(z_1,Tz_1)=\sqrt{10}/3>6/7$, the value of the right-hand side
of~\eqref{eq:family-fixed} at $k=1$.
\end{remark}

\section*{Computational checks and formalization}
A Lean formalization accompanies this paper.\footnote{%
\url{https://github.com/bogdan27182/htm2-paper}}
We also checked coefficient identities symbolically,
real-line equality examples with rational arithmetic, and comparison
bounds on tripods, including maps without fixed points. Random tests
do not replace the analytic proofs. The Lean project formalizes
Theorems~\ref{thm:family} and~\ref{thm:adaptive},
Corollary~\ref{cor:displacement}, the endpoint asymptotic constant, and
the bounds for an arbitrary initial point and for mappings satisfying
the stronger fixed-point inequality, including the real-line equality
examples. It takes the geodesic identities, CAT(0) comparison and the
Cauchy--Schwarz inequality for quasilinearization as explicit hypotheses.
Their derivation from the CAT(0) definition is not formalized. The
real-line model is proved within Lean. The external oracle lower bound
in Section~\ref{sec:oracle} is not formalized.

\section*{Acknowledgment}
The author used AI assistants for numerical experiments, code generation,
proof development, proof checking, and Lean formalization. The author
is responsible for reviewing the mathematical arguments and the results.

\end{document}